\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{ink}{HTML}{123E61}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Uniform thin matrix multiplication and output-sensitive triangle listing},pdfauthor={Yan Ru Pei},pdfkeywords={rectangular matrix multiplication, triangle listing, three-wise matrix multiplication, polynomial packing, word RAM}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\title{Uniform thin matrix multiplication and\\output-sensitive triangle listing}
\author{Yan Ru Pei\\[.2em]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 26, 2026\\[.25em]\small\href{https://doi.org/10.5281/zenodo.25664089}{\nolinkurl{https://doi.org/10.5281/zenodo.25664089}}}
\begin{document}
\maketitle

\begin{abstract}
We compute all exact counts of a binary three-wise matrix product of
outer length $n$ and inner length at most $n^{17/250}$ in deterministic
$n^3\operatorname{polylog}(n)$ time. This gives a deterministic algorithm
listing $t$ triangles in an $M$-edge graph in
$(M^{4500/3017}+t)\operatorname{polylog}(M)$ time. We choose the window
parameters in the reduction of Bringmann and Gorbachev so that three
ordinary products fit the strict asymmetric region of Uzna\'nski.
His word RAM bound suffices for all three. We also give a self-contained
alternative proof up to polylogarithmic factors, using a periodic packing
tree and accounting for the cost of generating the linear maps.
\end{abstract}

\section{Introduction}

The product of two thin matrices can have many more entries than the
two inputs combined. When the output is rectangular, the shorter side
and the longer side play different roles. For example, consider a
product with $2^{165p}$ rows, $2^{500p}$ columns and $2^{124p}$ inner
indices. Cutting the longer side into squares would require a
square-output algorithm with width exponent $124/165$. Keeping both
sides instead gives
\[
       \frac{124}{165}+\frac{124}{500}
              =\frac{82460}{82500}<1 .
\]
This small margin will suffice to compute the product in time
quasilinear in its output size. The example is the correction step in
the three-wise algorithm below.

Write $\widetilde O(f)$ for an upper bound by $f$ times a fixed
polynomial in the logarithm of the problem size, using $\log(2+s)$
at size $s$ to include small cases. We use a deterministic word RAM.
The word length is a sufficiently large constant multiple of the
logarithm of the problem size, so that polynomial storage can be
addressed. All costs include generating indices, circuits and constants.

\begin{theorem}\label{thm:three}
Let $X,Y,Z$ be binary arrays of shape $n\times n\times d_0$, where
$1\le d_0\le n^{17/250}$. In deterministic time $\widetilde O(n^3)$
one can compute all the integers
\[
      T(i,j,k)=\sum_{\ell=1}^{d_0}
           X(i,j,\ell)Y(i,k,\ell)Z(j,k,\ell)
                    \qquad (1\le i,j,k\le n).
\]
\end{theorem}

\begin{corollary}\label{cor:list}
All $t$ triangles of a simple undirected graph can be listed in
deterministic time $\widetilde O(n^{2250/767}+t)$ for $n$ vertices,
or $\widetilde O(M^{4500/3017}+t)$ for an edge list with $M$ edges
and word-sized vertex identifiers. The edge bound omits isolated
vertices. The polylogarithmic factor may multiply $t$ in both bounds.
\end{corollary}

Bringmann and Gorbachev \cite[Theorems~1.1 and~1.3]{BG} give inner
exponent $1/1536$ with polylogarithmic overhead and $1/15$ with
subpolynomial overhead. They supply both the cancellation identity
and the listing reduction that we use. We take a single growing
block in their window construction and bound the overlap moment by a
coefficient estimate. The three ordinary products then fit
Theorem~\ref{thm:thin} with fixed slack. The inequality $17/250>1/15$ is small, but the larger width and
the polylogarithmic cost hold simultaneously.

\subsection{The ordinary products}

\begin{theorem}\label{thm:thin}
Fix $\delta<1$. For integers $m,n\ge2$ and $w\ge1$ with
\[
                        \log_m w+\log_n w\le\delta ,
\]
one can multiply an $m\times w$ matrix by a $w\times n$ matrix in
$\widetilde O(mn)$ time with $\Theta(\log(mn))$-bit words.
The inputs may be signed integers of $O(\log(mn))$ bits, with exact
integer output, or residues modulo a supplied positive integer of
$O(\log(mn))$ bits. One algorithm for each fixed $\delta$ works for all
aspect ratios.
\end{theorem}

Uzna\'nski~\cite{Uznanski} tracks the orientations of polynomial products
to obtain asymmetric exponents. His subsequent paper
\cite[Theorem~5.1 and Appendix~H]{Thin} gives a stronger bound for
fixed powers. For outer lengths $S^a,S^b$ and width at most $S^c$,
$c<ab/(a+b)$, the stated deterministic word RAM cost is $O(S^{a+b})$
including setup for exact products of integers of magnitude $S^{O(1)}$.
Taking $S=2^p$ and reducing the result modulo our chosen power of two
suffices for every call in Section~\ref{sec:windows}.

In fact this fixed-power result implies Theorem~\ref{thm:thin}.
For $w\ge2$ round $\log_m w,\log_n w$ up to positive rationals
$\alpha,\beta$ on a fixed mesh of spacing less than $(1-\delta)/2$.
Then $\alpha+\beta<1$. Use $S=w$ and tile the output with sides
$w^{1/\alpha}, w^{1/\beta}$ rounded up, padding the last tile in each
direction. These sides are at most $m,n$. For exact powers let $D'$ clear
the denominators of $1/\alpha$ and $1/\beta$ and increase $S$ to the
least $2^{D'k}\ge w$. Pad each tile to the resulting integer powers
and the width to $S$. The extra factor is constant for each of the
finitely many shapes. Take $c=1$.
Split large signed entries into $O(\log(mn))$ signed base-$w$ digits,
multiply each pair of digit matrices and recombine the results.
Even if word sizes differ, each operation on the smaller words costs
at most a polylogarithmic factor. Width one is immediate.

We include a second derivation to exhibit the linear maps and their
generation directly. Tunc~\cite[Theorem~3]{Tunc} gives a circuit bound
in the same strict region, with fixed integer scalings counted as gates.
Our proof builds on the packing tree of Williams~\cite{Williams} and
the integer construction of AI Complexity Notes~3~\cite[\S3]{ACN3}.
Like the balancing in \cite[Appendix~E]{Thin}, we obtain growth rates
proportional to $p,1-p,p(1-p)$, here by repeating a fixed sequence of
choices on a tree. In this description $p$ is a frequency, independent
of the integer scale used in the application. We account for the cost of
separating products that have an input in common and use slack on both
sides to tile the output. Constants can be large, and the proof gives
no bound at equality.

Sections~\ref{sec:windows} and~\ref{sec:listing} give the application
using only the statement of Theorem~\ref{thm:thin}. Its independent
proof starts in Section~\ref{sec:packing}.

\section{Three products and a choice of windows}\label{sec:windows}

We prove Theorem~\ref{thm:three}. In the reduction of Bringmann and
Gorbachev~\cite[Theorem~3.3]{BG}, one first sums products over buckets
of pairs. This lets the next multiplication handle many output entries
at once. Each member of a bucket also receives unwanted contributions
from the other members. The cost of subtracting them depends on how
many distinct row indices can appear as partners of a given column.
We estimate that number before describing the three products.

\subsection{Parameters and overlap}

Let $p$ be the least positive integer with $n\le N=2^{500p}$. Pad
the three outer ranges to $N$ and the inner range to $D=2^{34p}$
with zeros. This suffices since $D=N^{17/250}$, and $N/n\le 2^{500}$.
Set
\[
\begin{aligned}
 d&=165p,& v&=627p,& B&=2^d,& A&=2^{335p},\\
 R&=2^{38p},& C&=2^v,& N&=AB=R2^{v-d},& CR&=BN.
\end{aligned}
\]
A window is a $d$-subset of $[v]=\{1,\ldots,v\}$. We use the
one-block family of \cite[Lemma~4.3]{BG}, with block size growing
with $p$. For fixed $H$ and a uniformly chosen window $H'$, its
overlap moment is
\[
 W=\mathbb E\,2^{|H\cap H'|}
   =\frac{[x^d](1+2x)^d(1+x)^{v-d}}{\binom vd}.
\]
Indeed each element chosen from $H$ contributes weight two.
The numerator is at most $(1+2x)^d(1+x)^{v-d}/x^d$ at every $x>0$.
For the denominator use
$\binom vd\ge (v/d)^d(v/(v-d))^{v-d}/(v+1)$, since $d$ is a mode
of the binomial distribution with $v$ trials and success probability
$d/v$. With $x=7/24$ and $d/v=5/19$ this gives
\begin{equation}\label{eq:window-cost}
 W\le (v+1)\left[\left(\frac{10}{7}\right)^{165}
                  \left(\frac{217}{228}\right)^{462}\right]^p
     <(v+1)2^{52p}.
\end{equation}
The strict inequality is the integer comparison
$10^{165}217^{462}<2^{52}7^{165}228^{462}$.

Following \cite[Lemma~4.2]{BG}, choose $2R$ windows greedily.
After choosing $j$ windows minimize the sum of weights against
those $j$ over all windows, breaking ties in lexicographic order.
Averaging bounds the minimum by $jW$. This is less than $2^d$
since $2R(v+1)2^{52p}<2^{165p}$ for $p\ge1$, so no window repeats.
The total weight of unordered pairs is at most $\binom{2R}{2}W$.
The sum of incident weights is twice this, hence fewer than $R$
windows have incident weight greater than $4RW$. Keep the $R$
lightest windows. Scanning all $2^v$ masks at every step costs
$O(2^v R^2\operatorname{poly}(p))$, well within $N^3$ up to
logarithms.

\subsection{Buckets and partners}

View $b\in[B]$ as a $d$-bit string and label $j\in[N]$ by a
retained window $H$ and a bit string on its complement. Their
bucket $c(b,j)$ is the $v$-bit string having bits $b$ in $H$ in
increasing order and the prescribed bits elsewhere. Each of the
$C$ buckets has one member for each retained window.

For each $j$ collect in $B_j$ every row $b'$ for which some pair
$(b',j')$ shares a bucket with a \emph{different} pair $(b,j)$.
As $b$ varies, the partner row belonging to a different window $H'$
can vary only on $H\cap H'$. Thus, as in \cite[Lemma~4.1]{BG},
\[
 |B_j|\le\sum_{H'\ne H}2^{|H\cap H'|}
       \le4RW\le4(v+1)2^{90p}.
\]
Enumerate bucket members and their partners and sort the resulting
lists in $\widetilde O(BNR)$ time. Split each sorted set $B_j$
into at most $4(v+1)$ chunks of size at most $2^{90p}$. This
absorbs the factor $v+1$ in \eqref{eq:window-cost} without changing
an inner dimension. Store the chunk number and position of each row.

\subsection{Cancellation}

Write $i=(a,b)\in[A]\times[B]$ and work modulo $2^{34p+1}$.
For a bucket $c$ let $F_c$ denote its members.

\paragraph{Bucket sums.}
For each $a,\ell$ use rows $c$, columns $k$ and inner indices $b'$.
Multiply the matrix with entries
$\sum_{j':(b',j')\in F_c}X((a,b'),j',\ell)$
by the matrix with entries $Y((a,b'),k,\ell)$. The product is
\[
 U(a,c,k,\ell)=\sum_{(b',j')\in F_c}
           X((a,b'),j',\ell)Y((a,b'),k,\ell).
\]

\paragraph{Contributions to members.}
For each $c,k$ use rows $a$, columns $(b,j)\in F_c$ and inner
indices $\ell$. Multiply $U(a,c,k,\ell)$ by $Z(j,k,\ell)$.
With $c=c(b,j)$ the result assigned to $(a,b,j,k)$ is
$\sum_\ell U(a,c,k,\ell)Z(j,k,\ell)$. The summand in $U$ from
$(b,j)$ gives precisely the desired contribution.

\paragraph{Correction.}
For each $a,j$ and each chunk of $B_j$, use rows $b$, columns $k$
and inner indices $(b',\ell)$ with $b'$ in the chunk. The two
entries to multiply at these indices are
\[
 \sum_{\substack{j':(b',j')\in F_{c(b,j)}\\(b',j')\ne(b,j)}}
                 X((a,b'),j',\ell)
 \qquad\text{and}\qquad Y((a,b'),k,\ell)Z(j,k,\ell).
\]
Pad the chunk with zeros and subtract each product from the member
output. Every unwanted term occurs in exactly one chunk. Even a
partner with $b'=b$ is removed, since exclusion is by pair.
The final residue is the exact count in $[0,D]$.

\paragraph{Cost.}
For dimensions $2^{xp},2^{yp}$ on the outside and $2^{zp}$ on the
inside, the test is $z(x+y)<xy$. The last column is the exponent
of the total output size in base $2^p$, ignoring polynomial factors
in $p$.
\begin{center}
\small
\begin{tabular}{@{}lrrrrcr@{}}
\toprule
Batch & Products & $x$ & $y$ & $z$ & $z(x+y)<xy$ & Total\\
\midrule
Bucket & $AD$ & 627&500&165&$185955<313500$&1496\\
Member & $CN$ & 335&38&34&$12682<12730$&1500\\
Correction & $\le4(v+1)AN$ &165&500&124&$82460<82500$&1500\\
\bottomrule
\end{tabular}
\end{center}
One may use $\delta=9999/10000$ in Theorem~\ref{thm:thin}
for all three rows. The modulus has $34p+2$ bits. Each input
matrix is no larger than its output, so initialization and direct
copies fit this budget. The first sums visit $N^2D$ input triples.
For the correction sums traverse the partners of each pair once per
$a,\ell$, adding to the position specified by the stored row rank.
This takes $\widetilde O(N^2DR)$ time. All work including setup
therefore takes $2^{1500p}\operatorname{poly}(p)=\widetilde O(n^3)$,
proving Theorem~\ref{thm:three}.

\section{Listing triangles}\label{sec:listing}

We give the deterministic reduction of Bringmann and Gorbachev
\cite[Theorem~5.1 and Lemma~5.4]{BG} to specify how the output term
enters Corollary~\ref{cor:list}. Put $\gamma=17/250$. Make three
copies of the vertex set. Between any earlier and later part keep
only edges going from a smaller to a larger label. Each original
triangle occurs exactly once. Pad each part to a common power of
two, still denoted $n$, and prepare an adjacency matrix.

At level $L$, a power of two dividing $n$, subdivide each part into
$L$ intervals of length $n/L$. A box is a triple of intervals. Call
it occupied if it contains a triangle. Start with all boxes at level
$s$, the least power of two at least $n^{3/(3+\gamma)}$. This gives
$(n/s)^3\le s^\gamma$. At subsequent levels double $L$ and test
only children of occupied boxes. The candidate set $\mathcal C$
contains every occupied box and after the first level has size
at most $8t$. At $L=n$ the occupied boxes report all triangles.

\subsection{Testing shifted boxes}

Take the smallest power of two $b\ge s$ satisfying
$b^3\ge2|\mathcal C|$, capped at $L$. Then $b^3=O(s^3+t)$.
Write each zero-based box index as $qb+r$ coordinatewise, with
$0\le r_i<b$. Choose a shift $z(q)$ of three $\log_2 b$-bit strings
per block $q$ and map the box to $y=r\oplus z(q)$ by bitwise
exclusive or.

One three-wise product tests whether each image has an occupied
preimage. Its common inner index consists of $q$ and three offsets
within intervals. There are
\[
             (L/b)^3(n/L)^3=(n/b)^3\le b^\gamma
\]
choices. For fixed inner index, the vertex in part $i$ is determined
by its offset and interval $q_i b+(y_i\oplus z_i(q))$. Each
adjacency bit therefore depends on just two image coordinates and
the inner index. Forming the three input arrays costs
$O(b^2(n/b)^3)$, and positivity of the count tests exactly the
claimed condition. If $b=L$ use the zero shift. Otherwise an image
with just one candidate preimage decides that candidate, since no
box outside $\mathcal C$ is occupied.

\subsection{Choosing shifts}

Let $U\subseteq\mathcal C$ be undecided, initially all candidates.
We isolate at least half of $U$ against \emph{all} of $\mathcal C$.
Consider ordered pairs in $U\times\mathcal C$ from different blocks.
For each of the $3\log_2 b$ image bits, process blocks in order.
Choose the current shift bit to minimize the number of pairs with
an earlier block that still have equal prefixes, counting both
directions. Each previously surviving pair is considered once, and
just one bit choice retains it. Thus each round halves the upper
bound on surviving pairs.

For implementation, maintain separate counters for the extended
prefixes of earlier members of $U$ and $\mathcal C$. For both bit
choices query the second counters with members of $U$ in the current
block and the first counters with members of $\mathcal C$ there.
Insert the block only after choosing its bit. Clearing and using
arrays of at most $b^3$ counters per bit costs $\widetilde O(b^3)$
in total since $(L/b)^3\le b^\gamma$ and $|\mathcal C|\le b^3/2$
when $b<L$. At most $|U||\mathcal C|/b^3\le |U|/2$ pairs survive.
Distinct boxes in the same block have distinct images. Tallying final
multiplicities thus identifies at least half of $U$ for which the
product decides occupancy. Repeat with the remaining $U$.

There are $O(\log(2n))$ tests per level and as many levels. Including
adjacency preprocessing, the cost is $\widetilde O(n^P+t)$ with
$P=9/(3+\gamma)=2250/767$.

\subsection{Edge lists}

For $M\ge1$ sort adjacency lists and take
$\Delta=\lceil M^{(P-1)/(P+1)}\rceil$. At each vertex of degree
at most $\Delta$ test all neighbor pairs, reporting a triangle only
at its smallest labeled vertex among those of degree at most $\Delta$.
This costs $\widetilde O(M\Delta)$. Use the vertex algorithm on the
induced graph of the at most $2M/\Delta$ remaining vertices.
The two terms balance at exponent $2P/(P+1)=4500/3017$.
Thresholds can be rounded by integer comparisons. Empty edge lists
take constant time. This proves Corollary~\ref{cor:list}.
\section{Packing convolutions at unequal rates}\label{sec:packing}

A product with $m$ rows, $n$ columns and inner dimension $w$ has
$mn$ outputs. We will charge the work to this area. To determine
how large $w$ can be, we need to track the growth of the two sides
separately. Uzna\'nski~\cite[pp.~1--2]{Uznanski} keeps track of
the orientations of polynomial products to obtain asymmetric
exponents with a subpolynomial loss. We first describe the local packing and the
three growth rates it permits. Section~\ref{sec:separation} converts
the rates into dimensions of actual matrix products.

\subsection{Coordinates and substitutions}

We write a bilinear map as a trilinear form on legs $X,Y,Z$, pairing
its output with the variables on $Z$. A direct sum uses disjoint
coordinates on all three legs. In a sum sharing leg $j$, the summands
may use the same coordinates on $j$ and have disjoint coordinates on
the other two legs. A tensor product takes Cartesian products of the
coordinate sets, leg by leg. Write $[k]T$ for a direct sum of $k$
copies of $T$.

An arrow $T\to U$ substitutes linear forms in the variables of $U$
for those of $T$, separately on each leg, and takes the constant
coefficient of the resulting trilinear form. We allow Laurent
polynomials over $\mathbb Q$ as coefficients of the substitutions.
To evaluate $U$, apply the $X$ and $Y$ substitutions to the inputs,
evaluate $T$, apply the transpose of the $Z$ substitution to the
output, and extract the constant coefficient. Successive arrows use
fresh indeterminates.

Let $D_s(d)$ have one coordinate on $s$ and $d$ paired coordinates
on the other two legs, as in $D_X(d)=X_0\sum_{i=0}^{d-1}Y_i Z_i$.
For a triple $E=(E_X,E_Y,E_Z)$ write
\[
 D(E)=D_X(E_X)\otimes D_Y(E_Y)\otimes D_Z(E_Z).
\]
Its form is $\sum_{i,j,k}X_{ik}Y_{kj}Z_{ij}$ with $E_Y$ rows,
$E_X$ columns and inner dimension $E_Z$. Tensoring two such forms
multiplies their dimensions componentwise. In particular the length
of the physical leg $Z$ is $E_X E_Y$.

The convolution $P(a,b)$ has terms $(i,j,i+j)$ for $0\le i<a$,
$0\le j<b$. We call the leg of length $a+b-1$ the long leg and allow
any permutation of the legs. A direct sum of $r=a+b-1$ scalar
multiplications supplies $P(a,b)$. Evaluate the two polynomials at
$0,\ldots,r-1$ and interpolate their product using the basis
\[
 \prod_{\substack{0\le j<r\\ j\ne i}}\frac{x-j}{i-j},
 \qquad 0\le i<r.
\]
The interpolant agrees with the product at $r$ points and both have
degree less than $r$. This trilinear identity can be permuted with
the legs.

\subsection{The local packing}

We use the unequal windows of Williams~\cite[Lemma~6.1]{Williams},
also used by Tunc~\cite[\S6.2]{Tunc}. The telescoping identity
comes from Pass~\cite[Theorem~3.1 and Eq.~(6), pp.~13--14]{Pass}.
The freedom to choose the last window will let us advance the three
lengths at different speeds.

\begin{lemma}\label{lem:windows}
Let $a,b,v\ge1$, $L=a+b-1$ and $c=L+v$. Let $j$ be the leg of
length $a$ in $P(a,b+1)$. From
$P(a,b+1)\otimes D_j(c)$ we obtain a sum sharing $j$ of $c+1$
copies of $P(a,b)$ and one copy of $P(a,v)$. In the last copy the
two nonshared legs exchange roles and the shared index is reversed.
All three coordinate counts are preserved.
\end{lemma}

\begin{proof}
Take a polynomial $F$ of length $a$, independent polynomials
$P_0,\ldots,P_c$ of length $b$, and a polynomial $Q$ of length
$a+v-1$ with coefficients $Q_r$ padded by zeros to length $c$.
Here length $k$ allows degrees $0$ through $k-1$. In the $c$
convolutions sharing $F$ form
\[
 W_r=F(P_r-xP_{r+1}+\varepsilon x^b Q_r),\qquad 0\le r<c.
\]
The middle terms cancel in the sum
\[
 \sum_{r=0}^{c-1}x^r W_r=FP_0-x^c FP_c+\varepsilon x^b FQ.
\]
Only the last term meets the interval of degrees $[L,c)$. Dividing
those coefficients by $\varepsilon$ gives, for $0\le k<v$,
\[
 [x^{a-1+k}]FQ=\sum_{i=0}^{a-1}F_{a-1-i}Q_{i+k}.
\]
This is the switched copy, with $Q$ now on its long leg.

The lowest $L$ coefficients of the sum give $FP_0$ modulo
$\varepsilon$. Given $FP_r$ modulo $\varepsilon$, subtract $W_r$,
discard the constant coefficient in $x$ and shift down by one to
recover $FP_{r+1}$ modulo $\varepsilon$. Thus the only division by
$\varepsilon$ acts on the uncontaminated interval. After contraction
the form is polynomial in $\varepsilon$, with the required constant
coefficient. The shared leg is unchanged, and the other lengths match by
\[
 (c+1)b+a+v-1=c(b+1),\qquad (c+1)L+v=c(L+1).
 \qedhere
\]
\end{proof}

\subsection{Three scores for a packing tree}

Following Williams~\cite[\S\S5--6]{Williams}, put a tensor at each
node of a finite tree. At an internal node the tensor $T$, together
with $D_j(c)$, supplies a sum of children sharing leg $j$. We require
the shared length to stay fixed and the lengths of the two other
legs to match in total, as in Lemma~\ref{lem:windows}. Write $z$
for the length of $Z$ in $T$ and $z_i$ for that length in child $i$.
For $j\ne Z$ give child $i$ probability $p_i=z_i/(cz)$. For $j=Z$
all $z_i=z$ and we use the uniform distribution.

A leaf $D(E)$ has scores $S_s=\ln E_s$, $s\in\{X,Y,Z\}$. For an
internal node with child scores $S_{s,i}$ set
\[
 S_s=\sum_i p_i S_{s,i}
       +\mathbf{1}_{s=j}\bigl(H(p)-\ln c\bigr),
 \qquad H(p)=-\sum_i p_i\ln p_i.
\]
All scores and entropies use natural logarithms. The term $-\ln c$
charges for the extra factor $D_j(c)$, while $H(p)$ measures how
many orders of the children will be available in a high tensor power.
Individual scores can be negative. At every node
\begin{equation}\label{eq:outer-sum}
 S_X+S_Y=\ln z.
\end{equation}
Indeed this holds at leaves. For $j=Z$ it passes to the parent by
averaging, and otherwise $\sum_i p_i\ln z_i+H(p)=\ln(cz)$.

\begin{proposition}\label{prop:rates}
Fix positive integers $a,b$, put $t=a+b$ and $p=a/t$. For each
positive integer $N$ there is a tree whose root is supplied by
$r=tN-1$ scalar multiplications and whose scores satisfy
\[
 (S_Y,S_X,S_Z)=\bigl(p,1-p,p(1-p)\bigr)\ln N+O(1).
\]
\end{proposition}

\begin{proof}
For lengths $(s_X,s_Y,s_Z)$ keep three trees. The root $T_\ell$
has long leg $\ell$ and short legs of lengths $s_i,s_j$ at the
other two labels. Their physical $Z$ lengths are
$z_X=z_Y=s_Z$ and $z_Z=s_X+s_Y-1$. Start with three scalar leaves
at $(1,1,1)$.

When $s_i$ increases by one, leave $T_i$ unchanged. For each
$\ell\ne i$ let $j$ be the third label. Apply Lemma~\ref{lem:windows}
with short lengths $s_j,s_i$, last window $s_\ell$ and
$c=s_X+s_Y+s_Z-1$, all taken before the increase. The new root
$T_\ell$ has $c+1$ children equal to the old $T_\ell$ and one
switched child equal to the old $T_i$ up to reversal. The switched
child has probability
\[
 \theta=\begin{cases}
  1/(c+2),&j=Z,\\
  z_i/\bigl(c(z_\ell+1)\bigr),&j\ne Z.
 \end{cases}
\]
In the second case one of $i,\ell$ is $Z$ and $z_i+z_\ell=c$.
Each ordinary child has probability $(1-\theta)/(c+1)$.

Reach $(a,b,t)$ by any increasing path. Starting at $(aN,bN,tN)$,
increment $X$ a total of $a$ times, then $Y$ a total of $b$ times,
then $Z$ a total of $t$ times. This varies the cycle
of Williams~\cite[\S6]{Williams}. Tunc~\cite[\S6.2 and
Proposition~14]{Tunc} also uses unequal packings and two growth
parameters. Here we follow each of the three scores through the
cycle. Throughout it $c=2tN+O(1)$ and $z_\ell=tN+O(1)$ for all
$\ell$, so $\theta=1/(2tN)+O(N^{-2})$. Writing $\rho$ for the
whole child distribution gives
\begin{align*}
 H(\rho)-\ln c
  &=(1-\theta)\ln(1+1/c)-(1-\theta)\ln(1-\theta)
      -\theta\ln(c\theta)\\
  &=1/(tN)+O(N^{-2}).
\end{align*}
The last logarithm contributes only $O(N^{-2})$ after multiplication
by $\theta$, since $c\theta=1+O(N^{-1})$.

For fixed $s$, let $V_N^s$ be the column of $s$-scores at the start
of the cycle, in row order $X,Y,Z$. Each increment mixes row
$\ell\ne i$ with row $i$ in proportions $1-\theta,\theta$, and
adds the entropy correction to row $\ell$ if $j=s$. The product
$P_N$ of the $2t$ mixing matrices is row-stochastic. Expanding this
fixed number of updates to first order gives
\begin{align*}
 V_{N+1}^s &= P_N V_N^s + d_s/N + O(N^{-2}),\\
 P_N &= I+J/N+O(N^{-2}),\qquad
 J=\mathbf{1}\pi^\top-I,\qquad \pi=(a,b,t)^\top/(2t),\\
 d_X&=(0,1,b/t)^\top,\qquad d_Y=(1,0,a/t)^\top,\qquad
 d_Z=(b/t,a/t,0)^\top .
\end{align*}
Indeed, off the diagonal, column $i$ of $J$ records the number of
increments of $i$ divided by $2t$. The row sums of $J$ vanish.
For $\ell\ne s$ the drift in row $\ell$ counts increments of the
third label divided by $t$, and row $s$ receives no drift.

Put $\mu_s=\pi^\top d_s$. The comparison vector
$U_N^s=\mu_s\ln N\,\mathbf{1}+d_s$ satisfies the same recurrence
up to $O(N^{-2})$, since $P_N\mathbf{1}=\mathbf{1}$ exactly and
$Jd_s+d_s=\mu_s\mathbf{1}$. The exact identity keeps the growing
logarithm out of the error. Row-stochastic matrices do not increase
the maximum norm, so summing the
residuals gives $V_N^s-U_N^s=O(1)$. The three means in order
$Y,X,Z$ are $a/t,b/t,ab/t^2$. Take the tree at $T_Z$, whose long
length $tN-1$ is also its scalar supply by interpolation.
\end{proof}

\section{From scores to disjoint products}\label{sec:separation}

Expanding a tensor power of a shared sum gives one summand per word
of child indices. Many words have the same child counts.
The two nonshared legs distinguish these words, but a
coordinate on the shared leg can still belong to all of them. We use
the digitwise separation of Williams~\cite[\S4.2 and \S5]{Williams}
over $\mathbb Q$, based on the quadratic separation of Amanov, van
den Berg and Zuiddam~\cite[Proposition~3.5]{AVZ}. The choice of digit lengths depends on whether
the shared leg carries output coordinates.

Fix a tree whose root is a convolution with long leg $Z$ of length
$r$. Interpolation supplies it from $r$ scalars. The moves have polynomial
contracted forms, as in Lemma~\ref{lem:windows}. At node $v$ let
$\pi_v$ be the product of probabilities on the path from the root,
where the empty product is one. Take $h\ge2$ divisible by a common
denominator $\Delta$ of the $\pi_v$, and set $m_v=h\pi_v$. At each
internal node write $j_v,c_v,p_v$ for its shared leg, extra dimension
and probability distribution. Reserve the factors $D_{j_v}(c_v)$ for
all moves at the outset, in the product $D(E)$ with
\[
 E_s=\prod_{v:\,j_v=s} c_v^{m_v}.
\]
For the fixed tree define
\[
 A_s=\sum_{v:\,j_v=s}\pi_v H(p_v),\qquad
 \sigma_X=\sigma_Y=1,\qquad \sigma_Z=-1 .
\]

\begin{lemma}\label{lem:separation}
For any fixed integer $u\ge2$ there is an explicit arrow
\begin{equation}\label{eq:block}
 [I]D(E)\longrightarrow [K]D(F),\qquad I\ge K ,
\end{equation}
in which all dimensions and counts are at most $\exp(O_u(h))$ and
\begin{align}
 \ln(F_s/E_s)&=h(S_s+\sigma_s A_s/u)+O_u(\ln h),
       \label{eq:perturbed}\\
 1\ \le\ \frac{I E_X E_Y}{K F_X F_Y}&\ \le\ h^{O_u(1)}.
       \label{eq:area}
\end{align}
Here $S_s$ denotes the root score. In the direction of the arrow,
each leg has nonincreasing coordinate count throughout.
\end{lemma}

\begin{proof}
\emph{Words of prescribed counts.}
At $v$ apply the move in $m_v$ tensor factors, using a common fresh
$\varepsilon$ for them. Since contraction of each factor leaves no
negative powers, the constant coefficient of the product is the
product of the constant coefficients. On the two nonshared legs
keep just the words having $m_i$ occurrences of each child $i$ of
$v$. The resulting summands, still sharing $j_v$, number
\[
 K_v=\frac{m_v!}{\prod_i m_i!},\qquad
 \ln K_v=m_v H(p_v)+O(\ln h),\qquad
 K_v\le \exp(m_v H(p_v)).
\]
The estimate follows by integrating $\ln x$ to obtain
$\ln(k!)=k\ln k-k+O(\ln(k+1))$. The inequality follows from the
probability bound $K_v\prod_i (p_v)_i^{m_i}\le1$.

\emph{Making the word visible on the shared leg.}
Put
\[
 B=h^u,\qquad
 T_v=\begin{cases} h^{u+1},& j_v\ne Z,\\ h^{u-1},&j_v=Z,\end{cases}
 \qquad \kappa_v=\min\{k\ge0:B^k\ge K_v\}.
\]
Use $R_v=(B+T_v-1)^{\kappa_v}$ disjoint copies of the current
tensor. The direct-copy index supplies $\kappa_v$ independent
convolution axes $P(B,T_v)$ by interpolation, tensored with the
current tensor. Put the length-$B$ index $i$ on the shared leg and
the other indices $y,z$ on the two nonshared legs, so $z=i+y$
digit by digit. Label each word injectively by a tuple
$b\in\{0,\ldots,B-1\}^{\kappa_v}$. Restrict $i$ to valid labels
and, in word $b$, restrict $z$ to
$b+\{0,\ldots,T_v-1\}^{\kappa_v}$.

In a fresh variable multiply the three coordinates by monomials
with respective exponents
\[
 \|i\|^2,\qquad \|b\|^2+2b\cdot y,\qquad -2b\cdot z .
\]
Both coordinates using $b$ know the word. On each convolution term
the exponents sum to $\|i-b\|^2$, so extraction of degree zero
forces $i=b$. Now $z-b=y$. Thus each word has its own coordinates
on all three legs and retains a factor $D_{j_v}(V_v)$, where
$V_v=T_v^{\kappa_v}$. We may now permute the factors into a common
child order and undo shared reversals separately in each word.
When $K_v=1$ the empty tuple implements the identity.

\emph{Order of operations.}
Process parents before children. At the root use $r^h$ scalar
copies to supply the $h$ root factors, carrying $D(E)$ and all
unused copy indices along. At each step the exposed child powers
have exactly the prescribed multiplicities in every independent
copy. The next separation acts within each such copy, consuming
only its own factor $R_v$ of the unused indices. Writing $e_{\ell,s}$
for the dimensions of a leaf in $D$ notation, we obtain
\[
 I=r^h\prod_v R_v,\qquad K=\prod_v K_v,\qquad
 F_s=\prod_{\ell\ \mathrm{leaf}} e_{\ell,s}^{m_\ell}
           \prod_{v:\,j_v=s}V_v,
\]
where unrestricted products over $v$ run over internal nodes.
Both interpolation steps have each leg length bounded by the
initial scalar count for that step. The local moves preserve
lengths, and restriction, scaling and permutation cannot increase
them. These statements still hold after tensoring with any factors
left untouched. Also $R_v\ge B^{\kappa_v}\ge K_v$, so $I\ge K$.

\emph{Dimensions and area.}
Rounding the digit count gives
\[
 0\le\kappa_v\ln B-\ln K_v<\ln B,\qquad
 \ln V_v=(1+\sigma_{j_v}/u)\ln K_v+O_u(\ln h).
\]
In particular $\kappa_v=O(h)$ and $\ln R_v=O_u(h)$, since
$\ln(B+T_v-1)/\ln B$ is bounded. Expanding the score recursion
gives
\[
 S_s=\sum_{\ell\ \mathrm{leaf}}\pi_\ell\ln e_{\ell,s}
       +\sum_{v:\,j_v=s}\pi_v\bigl(H(p_v)-\ln c_v\bigr).
\]
Substitution into the product for $F_s/E_s$ proves
\eqref{eq:perturbed}.

For \eqref{eq:area} we track the physical $Z$ length from the root
$z_{\mathrm{root}}=r$ to the leaves $z_\ell=e_{\ell,X}e_{\ell,Y}$.
At a node with $j_v\ne Z$, the local factor in the ratio of source
to target lengths is
\[
 \frac{(c_v z_v)^{m_v}}{K_v\prod_i z_i^{m_i}}\,\frac{R_v}{V_v}
 =\frac{\exp(m_v H(p_v))}{K_v}\,\frac{R_v}{V_v}.
\]
The first ratio on the right is between one and a polynomial in $h$,
and $1\le R_v/V_v\le(1+1/h)^{\kappa_v}$. For $j_v=Z$, the parent
and child $Z$ lengths cancel, leaving just
\[
 1\le R_v/K_v\le B(1+1/h)^{\kappa_v}.
\]
Indeed, in this case $B$ is the longer window and
$B^{\kappa_v}\le B K_v$. The factors telescope over a fixed number
of nodes, proving the area bound.
\end{proof}

\section{Supplying the first product and scheduling the tiles}
\label{sec:schedule}

Fix positive rationals $\alpha,\beta$ with $\alpha+\beta<1$.
For now assume
\begin{equation}\label{eq:fixed-pair}
 w\le m^\alpha,\qquad w\le n^\beta .
\end{equation}
We will use \eqref{eq:block} a constant number of times. Each use
must leave the factors $D(E)$ available for the next, and the first
use needs a way to supply the inner dimension $E_Z$. We adapt the
seed and tiling argument of \cite[\S3]{ACN3}.

\subsection{Choosing a block}

Take a rational $p=a/(a+b)$ strictly between $\beta$ and $1-\alpha$.
The ratios $S_Z/S_Y$ and $S_Z/S_X$ in Proposition~\ref{prop:rates}
tend to $1-p$ and $p$, respectively. Fix $N$ large enough for all
scores to be positive and
\[
 S_Z>\max\{\alpha S_Y,\beta S_X\}.
\]
Only now fix $u$ in Lemma~\ref{lem:separation}, since $A_s$ depends
on the entire tree. Taking $u$ sufficiently large preserves the
strict inequalities and positivity for the rates in bits
\[
 L_s=\frac{S_s+\sigma_s A_s/u}{\ln 2}.
\]
Choose positive rational bounds $P>L_Y$, $Q>L_X$, $G<L_Z$ with
$\max\{\alpha P,\beta Q\}<G$. All these choices are effective.
The tests reduce to strict comparisons of rational linear
combinations of natural logarithms of positive rationals. Clearing
the rational coefficients and exponentiating reduces each test to an
integer comparison, so finite searches suffice.

Put $M_s=\lfloor F_s/E_s\rfloor$. Equation~\eqref{eq:perturbed}
gives $\log_2 M_s=hL_s+O(\log_2 h)$ for large $h$. Trim the target
dimensions to $E_sM_s$, which restores the factors $D(E)$ and loses
at most a factor four in area whenever all $M_s\ge1$.

\subsection{The seed}

Start with $P(2,4)$, with $X$ of length two and $Z$ long. In the
ternary split used in \cite[\S3]{ACN3} (see also
\cite[proof of Lemma~4.2]{OAI} and \cite[Appendix~B]{Uznanski}), multiply $Y_1,Y_2$ by
$\varepsilon$ and $Z_2$ by $\varepsilon^{-1}$. Both terms using
$Z_2$ use a scaled $Y$ coordinate, so no negative powers survive.
The constant coefficient is
\[
 Y_0(X_0 Z_0+X_1 Z_1)
 +Y_3(X_0 Z_3+X_1 Z_4)
 +Z_2(X_1 Y_1+X_0 Y_2).
\]
These are two copies of $D_Y(2)$ and one copy of $D_Z(2)$ with
reversed $X$, all sharing $X$. Thus the seed tree has $r=5$,
$c=1$ and probabilities $(2/5,2/5,1/5)$.

Choose a fixed positive integer $d$ with $2^{dh}\ge E_Z$, possible
since $\ln E_Z$ is a fixed multiple of $h$. Apply
Lemma~\ref{lem:separation} to this tree with $h_0=5dh$, and write
$I_0,K_0,F^0$ for the resulting parameters. Its initial dimensions
are all one. Only the third child contributes to the inner
dimension, since separation acts on $X$. Hence $F^0_Z=2^{dh}$,
which we trim to $E_Z$ without loss of area.

Tensor this arrow with $D_X(E_X)\otimes D_Y(E_Y)$. This outer
product costs $E_XE_Y$ scalar multiplications by projecting onto
one pair of input coordinates for each output. We have obtained,
from $I_0E_XE_Y$ scalars, $K_0$ disjoint products of dimensions
\[
 (E_X F^0_X,\ E_Y F^0_Y,\ E_Z)
\]
in $D$ notation. The area ratio remains polynomial in $h$, and
$\log_2 F^0_X,\log_2 F^0_Y=O(h)$.

\subsection{Enough tiles to fill each direct sum}

Apply $q$ blocks after the seed, leaving all factors beyond $D(E)$
untouched in each block. A final tile has row count $r_h$, column
count $c_h$ and inner width $b_h$ given by
\[
 r_h=E_Y F^0_Y M_Y^q,\qquad c_h=E_X F^0_X M_X^q,\qquad
 b_h=E_Z M_Z^q.
\]
For sufficiently large fixed $q$ and then all sufficiently large $h$,
\begin{equation}\label{eq:tile-size}
 \log_2 r_h\le qhP,\qquad
 \log_2 c_h\le qhQ,\qquad
 \log_2 b_h\ge qhG .
\end{equation}
Indeed the seed contributes $O(h)$ to the logarithms independently
of $q$, while each of the $q$ blocks contributes $hL_s+O(\log_2 h)$.

Take a constant $C$ independent of $q$ with
$\log_2\max\{I,I_0E_XE_Y\}\le Ch$ for large $h$. Enlarge $q$ so that
\begin{equation}\label{eq:tile-slack}
 q\bigl((G/\alpha-P)+(G/\beta-Q)\bigr)>C .
\end{equation}
Both differences are positive. For $w\ge2$ take
\[
 h=\Delta\left\lceil
       \frac{\lceil\log_2 w\rceil}{qG\Delta}
     \right\rceil.
\]
Thus $qhG-\log_2 w$ is nonnegative and bounded. For sufficiently
large $w$, \eqref{eq:fixed-pair} and \eqref{eq:tile-size} give
$b_h\ge w$, $r_h\le m$ and $c_h\le n$. The number of tiles
$J=\lceil m/r_h\rceil\lceil n/c_h\rceil$ then satisfies
\begin{align*}
 \log_2 J
 &\ge \log_2(mn)-\log_2(r_h c_h)\\
 &\ge qh\bigl((G/\alpha-P)+(G/\beta-Q)\bigr)-O(1)\ge Ch .
\end{align*}
Also $Jr_h c_h\le4mn$. Pad at the two outer boundaries and extend
the inner dimension by zeros to $b_h$.

Work backwards from these $J$ tiles. To obtain $J'$ products
through a block, request $I\lceil J'/K\rceil$ products at its
source, filling unused target slots with zeros. Because $I\ge K$,
the request count never decreases. In particular $J'\ge J\ge I$,
so the ceiling costs at most a factor two. The same holds at the
seed since $J\ge I_0 E_X E_Y\ge K_0$. Factors carried unchanged
through a block multiply both areas by the same quantity. Therefore
\eqref{eq:area}, the constant trimming losses and the ceilings give
a total scalar count of $mn\,h^{O(1)}$ over this fixed number of
blocks. In the forward direction no leg increases its coordinate
count, even with unused slots included. This bounds the input space
for the padded tiles, including repeated rows and columns, by the
same scalar count.

\subsection{Effective choices and small widths}

One can bound $C$ and the seed contributions in \eqref{eq:tile-size}
by rational constants without estimating a convergence threshold.
For example, at a node with $k_v$ children, $K_v\le k_v^{m_v}$ gives
\[
 \kappa_v\le 1+\frac{m_v\log_2 k_v}{u\log_2 h},\qquad
 \log_2 R_v\le\kappa_v\bigl(1+(u+1)\log_2 h\bigr).
\]
Using $\log_2 h\le h$ and bounding the logarithms of fixed integers
by their bit lengths gives linear bounds in $h$, also for the seed
at $h_0=5dh$. These bounds and the rational margins in the choice
of $P,Q,G$ suffice to choose $q$.

Check $h\ge2$ before forming the blocks, then check $M_s\ge1$,
$b_h\ge w$, $r_h\le m$, $c_h\le n$ and
$J\ge\max\{I,I_0E_XE_Y\}$. For $w=1$ or a failed check use direct
summation. The estimates above ensure this happens only for bounded
$w$, so direct summation costs $O(mn)$ arithmetic operations on
numbers of $O(\log_2(mn))$ bits. The tests, dimensions and copy
counts use integer products, factorials and comparisons on numbers
of $\operatorname{polylog}(mn)$ bits.

\section{Construction and bit complexity}\label{sec:wordcost}

We now implement the arrows for the fixed pair $(\alpha,\beta)$.
The scalar count bounds how many coordinates must be handled in
each pass. Two further bounds are needed, one for constructing and
applying the linear maps and one for the size of each coordinate.

\paragraph{Indexing and linear maps.}
Each move in a fixed tree has constant dimensions and acts one
tensor factor at a time. For each node there are $O(h)$ axes of
length polynomial in $h$, including the auxiliary convolution axes.
Evaluation and interpolation use dense matrices along one axis at
a time, repeated independently for each choice of the other
indices. The transpose uses the transposed matrices in reverse
order. Restrictions, permutations and their transposes use the same
index calculations, with zeros inserted as needed.

For word labels, order the words of the prescribed counts
lexicographically. At each position count completions for each
smaller possible letter by the multinomial coefficient of the
remaining counts. Adding these counts gives the rank, whose
base-$B$ digits give the label. Conversely, compare a rank with
the successive counts and subtract the skipped intervals to
reconstruct the word. This uses factorials only up to the tensor
power. The axis matrices and factorial tables take polynomially
many bit operations in $h$ to construct. Each pass uses polynomially
many operations in $h$ per source coordinate, with address
arithmetic on $O(\log_2(mn))$-bit indices. In particular we need
no table enumerating all word labels in advance.

\paragraph{Coefficient extraction.}
Give each internal node in each block, including the seed, fresh
variables for its move and its separation. Use the same variables
across the factors of that powered move and across independent
copies of the block. The number of variables is constant because
the trees and $q$ were fixed before choosing $h$. Each exponent
has magnitude polynomial in $h$, even after summing over all axes.
For instance the separation exponents are sums of $O(h)$ products
of two digits of polynomial size.

Keep full Laurent coefficient arrays, including negative degrees
on individual legs. Each array has size polynomial in $h$. The
constant coefficient in all variables recovers the composed
arrow, since later substitutions are independent of the earlier
variables and the earlier extractions can therefore be performed
first. The computation consists of linear maps on the two inputs,
one layer of scalar multiplications of Laurent polynomials, and
transposed linear maps followed by extraction on the output.

\paragraph{Exact arithmetic.}
For interpolation at $0,\ldots,k-1$, the denominator in the
$i$th Lagrange product has absolute value $i!(k-1-i)!$, dividing
$(k-1)!$. The sum of absolute numerator coefficients is at most
$\prod_{0\le j<k}(1+j)=k!$. Thus each axis matrix, including
evaluation by integer powers, has a common denominator and
numerators of bit length polynomial in $h$.

Use a common denominator for all coordinates in each linear
layer. Its growth per layer is polynomial in $h$ in bits, since
the same axis tables serve all fibers and there are only
polynomially many distinct tables. After clearing denominators,
multiplication by a matrix entry adds its bit length to the
numerator bound. Summation adds at most the logarithm of the
number of terms, up to rounding. Even the logarithm of the total
coordinate count is $O(\log_2(mn)+\log_2(h+1))$. There are only
polynomially many layers in $h$, and at the single bilinear layer
the input bit bounds add, with a further logarithmic allowance for
summing coefficient products. Since $h=O(\log_2(mn))$, all
integers used have $\operatorname{polylog}(mn)$ bits.

The extracted coefficients are integer dot products. Divide by
the final common denominator exactly. For a supplied positive
modulus lift input representatives to integers and reduce the
outputs only after this division, so the denominator need not be
invertible modulo the supplied integer. Schoolbook arithmetic on
multiple words suffices. Including setup and filling the tiles,
the time and space are $mn\,\operatorname{polylog}(mn)$. A
sufficiently large fixed multiple of $\log_2(mn)$ bits per word
therefore suffices for all addresses.

\begin{proof}[Proof of Theorem~\ref{thm:thin}]
Use a finite cover as in Tunc~\cite[proof of Theorem~1]{Tunc}.
Fix a positive integer $L$ with $2/L<1-\delta$. Round $\log_m w$ and
$\log_n w$ up to positive multiples $\alpha,\beta$ of $1/L$,
taking $1/L$ at zero. Then
$\alpha+\beta\le\delta+2/L<1$ and \eqref{eq:fixed-pair} holds.
The first numerator $L\alpha$ is the least positive integer $i$
with $w^L\le m^i$, and the second is obtained in the same way
using $n$. Thus the choice uses exact integer comparisons.
The finitely many pairs depend only on $\delta$, so the bounds
just proved admit a common polynomial in $\log_2(mn)$ over all
aspect ratios.
\end{proof}

\clearpage
\section*{Preparation and review}
OpenAI Codex agents developed the arguments and drafted the text.
Other agents in the same model family checked the proofs informally.
This preprint has not undergone peer review or formal verification.

\end{document}